%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Self-banning rows (OEIS A398589): the periodic part replays the opening run n, n+1, ... for exactly 2, 3 or 4 terms, according as n is odd, even but not divisible by 3, or divisible by 6 (all n >= 3 except n = 12)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05A05, 11B37, 05C15},
  pdfkeywords={self-banning sequence, OEIS A398589, eventually periodic sequence, S-packing colouring, least non-divisor, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\input{numbers.gen.tex}

\title[Self-banning rows (OEIS A398589)]{Self-banning rows (OEIS A398589): the periodic part replays the opening run $n, n+1, \dots$ for exactly $2$, $3$ or $4$ terms, according as $n$ is odd, even but not divisible by $3$, or divisible by $6$ (all $n \ge 3$ except $n = 12$)}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 10, 2026}
\subjclass[2020]{05A05, 11B37, 05C15}
\keywords{self-banning sequence, OEIS A398589, eventually periodic sequence, S-packing colouring, least non-divisor, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $15$ of $15$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/self-banning-rows-opening-run-departure}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Row $n \ge 1$ of OEIS~A398589 starts at $a_n(0)=n$ and for $t\ge 1$ takes the least integer $v\ge n$ absent from the preceding $v$ terms. Every row satisfies $a_n(t)\le (n+1)^2$ and is eventually periodic, with purely periodic rows $n=1$ (period $4$) and $n=2$ (period $36$). We prove that for every $n \ge 3$ and every aligned periodic multiple $Q$, $a_n(Q+i)=n+i$ holds for $i<s_0(n)$ and fails at $s_0(n)$, where $s_0(12)=5$, and for $n \ne 12$, $s_0(n)=\min(m(n),4)$ equals $2$ ($n$ odd), $3$ (even $3\nmid n$), or $4$ ($6\mid n$). Pure-periodic four-symbol clocks and backward chains eliminate late recurrence. The main theorem, its corollary, and $13$ clock/departure propositions ($15$ core results; 30 of 30 compared statements including $15$ supporting lemmas) are verified in pure Lean~4 without Mathlib, matching $10$ full rows ($3\le n\le 12$) and $34$ projected rows ($n\le 36$). AI systems produced the proof and formalization. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/self-banning-rows-opening-run-departure}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Fix an integer $n \ge 1$. Row $n$ of OEIS~A398589~\cite{oeisA398589} starts at $a_n(0) = n$, and for $t \ge 1$ takes the least integer $v \ge n$ missing from $a_n(t-1), \dots, a_n(\max(0, t-v))$. Because any value $v < n + s$ at index $s \le n$ already occurs at index $v - n$ within its own ban distance $v$, every row opens with $a_n(s) = n + s$ ($0 \le s \le n$). Every row also satisfies $a_n(t) \le (n+1)^2$ (Lemma~\ref{lem:upper-bound}; cf.~\cite{levzzzlean,trureturing}), forcing eventual periodicity with least period $L(n) > 0$. Rows $n = 1$ (period $4$, OEIS~A364447~\cite{oeisA364447}) and $n = 2$ (period $36$, OEIS~A399708~\cite{oeisA399708}) are purely periodic, whereas $n = 3$ (preperiod $47$, period $32$, OEIS~A399709~\cite{oeisA399709}) agrees only on $i = 0, 1$ ($3, 4$) before departing to $6 \neq 5$ at $i = 2$ (Table~\ref{tab:rows3to12}).

\begin{figure}[tbp]
  \centering
  \includegraphics[width=0.58\textwidth]{figures/discovery_architecture.png}
  \caption{End-to-end architecture determining $s_0(n)$ across all rows $n \ge 3$ of OEIS~A398589: residue-class partition, pure-periodic low-symbol clocks $P_2$, $P_3$, $P_4$, and backward predecessor elimination (including the $30k$-group negative corridor for $n = 12k$, $k \ge 3$).}
  \label{fig:arch}
\end{figure}

Call $Q \in \mathbb{N}$ an \emph{aligned periodic multiple} of $a_n$ if $L(n) \mid Q$ and $a_n(t + L(n)) = a_n(t)$ for all $t \ge Q$; every aligned multiple shares the same periodic word $s \mapsto a_n(Q + s)$. We write $\operatorname{HasDepartureIndex}(n, s)$ when an aligned multiple exists and every aligned $Q$ satisfies $a_n(Q + i) = a_n(i)$ for $i < s$ and $a_n(Q + s) \neq a_n(s)$. Theorem~\ref{thm:main} settles $s_0(n)$ for all $n \ge 3$, including the unique exception $n = 12$.

\begin{highlightbox}
\begin{theorem}[Main Departure Law]\label{thm:main}
For every integer $n \ge 3$, row $n$ of OEIS~A398589 satisfies $\operatorname{HasDepartureIndex}(n, s_{\exp}(n))$, where
\[
  s_{\exp}(n) :=
  \begin{cases}
    5, & \text{if } n = 12, \\
    2, & \text{if } n \neq 12 \text{ and } n \equiv 1 \pmod{2}, \\
    3, & \text{if } n \equiv 2 \text{ or } 4 \pmod{6}, \\
    4, & \text{if } n \neq 12 \text{ and } 6 \mid n.
  \end{cases}
\]
Thus $a_n(Q+i) = n+i$ holds for $0 \le i < s_{\exp}(n)$ and fails at $i = s_{\exp}(n)$ for every aligned periodic multiple $Q$. In particular, no row $n \ge 3$ is purely periodic.
\end{theorem}
\end{highlightbox}

For all $n \ne 12$, the three congruential regimes $2, 3, 4$ collapse to a single arithmetic formula involving the least positive non-divisor function $m(n) := \min\{d \ge 1 : d \nmid n\}$ (OEIS~A007978~\cite{oeisA007978}).

\begin{corollary}[Least non-divisor formulation]\label{cor:lnd}
For every integer $n \ge 3$ with $n \ne 12$, row $n$ of OEIS~A398589 satisfies $\operatorname{HasDepartureIndex}(n, \min(m(n), 4))$.
\end{corollary}

\begin{proposition}[Arithmetic equivalence away from $12$]\label{prop:expected-lnd}
For every integer $n \ge 3$ with $n \ne 12$, $s_{\exp}(n) = \min(m(n), 4)$.
\end{proposition}

\begin{lemma}[Uniqueness]\label{lem:dep-unique}
For any $n \in \mathbb{N}$ and any indices $s_1, s_2 \in \mathbb{N}$, if both $\operatorname{HasDepartureIndex}(n, s_1)$ and $\operatorname{HasDepartureIndex}(n, s_2)$ hold, then $s_1 = s_2$.
\end{lemma}

Across $6 \mid n$ ($m = n+1$, $E = m+4$), parity of $k = n/6$ splits $m \bmod 4$: odd $k$ ($m \equiv 3$) steers $4j+1$ off $m \mathbb{Z}$ until $-E$ hits Symbol~$3$ at $j = 3k+2$, whereas $n = 12k'$ ($m \equiv 1$) hits Symbol~$1$ at $j = 3k'$. At $n = 12$, $P_4(12) = \val{p4_12}$ absorbs phase~$4$ across $\val{n12_sym5_uses}$ uses before departing at $i = 5$; for $k' \ge 3$, opposite envelopes pinch inside a $30k'$-group negative corridor after $J(k') = 3k'(36k'+7)$ steps.

\begin{paperbox}[htbp]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Direct verification of the exception $n = 12$ (period $\val{p4_12}$, departure $5$)\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
n, L, w = 12, 13**2 * 7 * 5, 169
a, last = [], {}
for t in range(2 * L + w):
    v = n
    while t - last.get(v, -v-1) <= v: v += 1
    a.append(v); last[v] = t
assert a[L:L+w] == a[2*L:2*L+w]
s = next(i for i in range(n) if a[L+i] != a[i])
assert s == 5 and a[L+s] == 18
\end{Verbatim}
\end{paperbox}

\begin{table}[tbp]
  \centering
  \caption{Full rows $3 \le n \le 12$ of OEIS~A398589 computed from the greedy definition: period $L(n)$, preperiod $T_0(n)$, $s_0(n)$, and periodic prefix (departing term bold).}
  \label{tab:rows3to12}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}r r r r l@{}}
    \hcstoprule
    $n$ & $L(n)$ & $T_0(n)$ & $s_0$ & $a_n(Q), \dots, \mathbf{a_n(Q + s_0)}$ \\
    \midrule
    \valtable{rows_3_to_12}
    \hcsbottomrule
  \end{tabular}
\end{table}

\noindent\textbf{Paper outline.} First, Section~\ref{sec:defs} establishes formal bounds and rows $1$--$2$. Second, Section~\ref{sec:proofs} proves all departure regimes using pure-periodic clocks ($K = 1..4$) and backward chains. Third, Sections~\ref{sec:comp} and~\ref{sec:prior} summarize computation, prior work, and open questions.

\section{Definitions, Well-Definedness, and Foundational Bounds}\label{sec:defs}

Throughout, $\mathbb{N} = \{0, 1, \dots\}$ with Euclidean division ($0 \le q \bmod d < d$ for $d > 0$); $a_0 \equiv 0$, so below $n \ge 1$ (or $n \ge 3$).

\begin{definition}[Self-banning predicate and row sequence]\label{def:row}
For a sequence $a : \mathbb{N} \to \mathbb{N}$ and indices $t, v \in \mathbb{N}$, value $v$ is \emph{banned} at time $t$ (written $\operatorname{IsBanned}(a, t, v)$) if there exists $s \in \mathbb{N}$ such that $s < t$, $t \le s + v$, and $a(s) = v$. For $n \in \mathbb{N}$, we say $a$ satisfies $\operatorname{IsSelfBanningRow}(n, a)$ if for every $t \in \mathbb{N}$,
\[\begin{aligned}
  n &\le a(t), \qquad \neg \operatorname{IsBanned}(a, t, a(t)), \\
  &\text{and}\quad \forall w \in [n, a(t)),\; \operatorname{IsBanned}(a, t, w).
\end{aligned}\]
We write $a_n : \mathbb{N} \to \mathbb{N}$ for the computable sequence searching upward from $n$ against the reverse prefix $[a_n(t-1), \dots, a_n(0)]$.
\end{definition}

\begin{definition}[Eventual period, aligned multiple, and departure index]\label{def:period}
Let $a : \mathbb{N} \to \mathbb{N}$. A positive integer $L > 0$ is an \emph{eventual period from $T$} ($\operatorname{IsEventualPeriodFrom}(a, L, T)$) if $a(t + L) = a(t)$ for all $t \ge T$. It is an \emph{eventual period} ($\operatorname{IsEventualPeriod}(a, L)$) if such $T \in \mathbb{N}$ exists. It is the \emph{least eventual period} ($\operatorname{IsLeastEventualPeriod}(a, L)$) if also $L \le L'$ for every eventual period $L'$ of $a$. Next, $Q \in \mathbb{N}$ is an \emph{aligned periodic multiple} ($\operatorname{IsAlignedMultiple}(a, Q)$) if $\operatorname{IsLeastEventualPeriod}(a, L)$, $L \mid Q$, and $\operatorname{IsEventualPeriodFrom}(a, L, Q)$ hold for some $L$. Finally, $\operatorname{HasDepartureIndex}(n, s)$ holds when an aligned multiple exists and every aligned multiple $Q$ of $a_n$ satisfies $a_n(Q + i) = a_n(i)$ ($i < s$) with $a_n(Q + s) \neq a_n(s)$.
\end{definition}

\begin{definition}[Low-symbol projection and expected departure]\label{def:proj}
For $n, K \in \mathbb{N}$, the $K$-symbol projection $\operatorname{rowProj}(n, K) : \mathbb{N} \to \mathbb{N}$ is defined by
\[
  \operatorname{rowProj}(n, K, t) :=
  \begin{cases}
    a_n(t), & \text{if } a_n(t) < n + K, \\
    0, & \text{if } a_n(t) \ge n + K,
  \end{cases}
\]
recording the exact positions of the lowest $K$ alphabet symbols $\{n, n+1, \dots, n+K-1\}$ while collapsing all larger symbols onto $0$. For $n \in \mathbb{N}$, $s_{\exp}(n)$ equals $5$ if $n = 12$, else $2$ if $n \equiv 1 \pmod 2$, else $3$ if $3 \nmid n$, else $4$; and $m(n)$ denotes the least $d \ge 1$ with $d \nmid n$.
\end{definition}

\subsection{Well-definedness, opening run, and quadratic bound}

\begin{lemma}[Specification correctness]\label{lem:row-spec}
For every $n \in \mathbb{N}$, the computable sequence $a_n$ satisfies $\operatorname{IsSelfBanningRow}(n, a_n)$.
\end{lemma}

\begin{proof}
At time $t$, testing candidates $v \ge n$ against $\{a_n(s) : \max(0, t-v) \le s < t\}$ halts within $t + 1$ steps at the least unbanned integer $\ge n$.
\end{proof}

\begin{lemma}[Uniqueness of each row]\label{lem:row-unique}
For any $n \in \mathbb{N}$ and $a, b : \mathbb{N} \to \mathbb{N}$, if $\operatorname{IsSelfBanningRow}(n, a)$ and $\operatorname{IsSelfBanningRow}(n, b)$, then $a = b$.
\end{lemma}

\begin{proof}
By strong induction on $t$, equal prefixes $s < t$ yield identical banned sets $\operatorname{IsBanned}(\cdot, t, v)$, forcing $a(t) = b(t)$.
\end{proof}

\begin{lemma}[Opening run]\label{lem:opening-run}
For every $n \in \mathbb{N}$ and every $0 \le s \le n$, $a_n(s) = n + s$.
\end{lemma}

\begin{proof}
By strong induction on $s \le n$, each $w \in [n, n+s)$ appeared at $r = w - n < s$ ($s \le n \le w \le r + w$) and is banned, while earlier values are $< n + s$, leaving $n + s$ minimal.
\end{proof}

By Lemma~\ref{lem:first-clock} (proved independently below by strong induction on $t$), blocks of length $m = n + 1$ allocate one slot to $n$:

\begin{lemma}[Quadratic upper bound]\label{lem:upper-bound}
For every $n \ge 1$ and every $t \in \mathbb{N}$, $a_n(t) \le (n + 1)^2$.
\end{lemma}

\begin{proof}
Set $m = n + 1$, $M = m^2$, and $W = [\max(0, t - M), t - 1]$. As $a_n(s) = n$ on $m \mid s$ (Lemma~\ref{lem:first-clock}), $W$ holds $\le nm$ non-multiples; if $a_n(t) > M$, banning each $v \in \{n+1, \dots, M\}$ injects $nm + 1$ values into $\le nm$ non-multiples, a contradiction.
\end{proof}

\subsection{Eventual periodicity, divisibility, and rows $1$ and $2$}

\begin{theorem}[Eventual periodicity]\label{thm:eventual-periodic}
For every $n \ge 1$, row $a_n$ has a least eventual period $L(n) > 0$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:upper-bound}, $a_n(t) \in \{n, \dots, B\}$ ($B = (n+1)^2$), so transitions at $t \ge B$ depend only on $(a_n(t-B), \dots, a_n(t-1)) \in \{n, \dots, B\}^B$. By pigeonhole, matching windows $B \le T < T'$ give eventual period $T' - T > 0$ and least period $L(n) \in \mathbb{N}_{>0}$.
\end{proof}

\begin{lemma}[Divisibility of eventual periods]\label{lem:period-dvd}
If $\operatorname{IsLeastEventualPeriod}(a, L)$ and $\operatorname{IsEventualPeriod}(a, P)$, then $L \mid P$.
\end{lemma}

\begin{proof}
Writing $P = q L + r$ ($0 \le r < L$), for large $t$, $a(t + r) = a(t + r + qL) = a(t + P) = a(t)$, so minimality gives $r = 0$.
\end{proof}

\begin{lemma}[Least-period uniqueness]\label{lem:period-unique}
If sequence $a$ satisfies $\operatorname{IsLeastEventualPeriod}(a, L_1)$ and $\operatorname{IsLeastEventualPeriod}(a, L_2)$, then $L_1 = L_2$.
\end{lemma}

\begin{proof}
Follows from $L_1 \le L_2$ and $L_2 \le L_1$.
\end{proof}

\begin{lemma}[Existence of aligned periodic multiples]\label{lem:aligned-exists}
For every $n \ge 1$, there exists $Q \in \mathbb{N}$ such that $\operatorname{IsAlignedMultiple}(a_n, Q)$.
\end{lemma}

\begin{proof}
With $L, T$ from Theorem~\ref{thm:eventual-periodic}, $Q = T L$ satisfies $L \mid Q$ and $Q \ge T$.
\end{proof}

\begin{lemma}[Canonical tail invariance across aligned multiples]\label{lem:aligned-eq}
If $\operatorname{IsAlignedMultiple}(a, Q_1)$ and $\operatorname{IsAlignedMultiple}(a, Q_2)$, then $a(Q_1 + s) = a(Q_2 + s)$ for all $s \in \mathbb{N}$.
\end{lemma}

\begin{proof}
Both multiples share the same $L$ (Lemma~\ref{lem:period-unique}), say $Q_1 = k_1 L$ and $Q_2 = k_2 L$, so $a(Q_1 + s) = a((k_1 + k_2)L + s) = a(Q_2 + s)$.
\end{proof}

Lemma~\ref{lem:dep-unique} follows directly from Definition~\ref{def:period}; Lemmas~\ref{lem:row-one}--\ref{lem:row-two} separate $n = 1, 2$ from Theorem~\ref{thm:main}.

\begin{lemma}[Pure periodicity of row $1$]\label{lem:row-one}
Row $a_1$ is purely periodic with threshold $T = 0$ and least eventual period $L(1) = 4$.
\end{lemma}

\begin{proof}
Prefix $(a_1(0), \dots, a_1(7)) = (1, 2, 1, 3, 1, 2, 1, 3) \subseteq \{1, 2, 3\}$ (ban range $< 4$) propagates period~$4$ for $t \ge 0$, and $(1,2,1,3)$ rules out periods $1, 2, 3$.
\end{proof}

\begin{lemma}[Pure periodicity of row $2$]\label{lem:row-two}
Row $a_2$ is purely periodic with threshold $T = 0$ and least eventual period $L(2) = 36$.
\end{lemma}

\begin{proof}
On $0 \le t < \val{row2_double}$, $a_2(t) \in \{2, \dots, 7\}$ ($7 < 36$) and $a_2(36 + j) = a_2(j)$ ($0 \le j < 36$), propagating period~$36$ globally; checking proper divisors $L' \mid 36$ (Lemma~\ref{lem:period-dvd}) yields minimality.
\end{proof}

When $\operatorname{rowProj}(n, K)$ has least eventual period $P$ ($K \in \{2, 3, 4\}$, Propositions~\ref{prop:proj2-least}, \ref{prop:proj3-least}, \ref{prop:proj4-least}) and inherits $L(n)$, Lemma~\ref{lem:period-dvd} gives $P \mid L(n) \mid Q$, so pure $P$-periodicity forces $a_n(Q + i) = a_n(i)$ whenever $a_n(i) < n + K$.

\section{Complete Proof of the Departure Law}\label{sec:proofs}

\subsection{First and second clocks, and departure for odd \texorpdfstring{$n \ge 3$}{n >= 3}}\label{sec:odd}

\begin{lemma}[First-symbol clock]\label{lem:first-clock}
For every $n \ge 1$ and $t \in \mathbb{N}$, $a_n(t) = n$ if and only if $(n + 1) \mid t$.
\end{lemma}

\begin{proof}
Strong induction on $t$. By Lemma~\ref{lem:opening-run}, $a_n(0) = n$. If $(n + 1) \mid t$ with $t > 0$, any earlier $s < t$ with $a_n(s) = n$ satisfies $(n+1) \mid s$, whence $s \le t - (n + 1)$ and $t > s + n$, leaving $n$ unbanned at $t$, so $a_n(t) = n$. Conversely, if $(n+1) \nmid t$, take $s = (n+1) \lfloor t / (n+1) \rfloor < t$; then $t \le s + n$ and $a_n(s) = n$ by the induction hypothesis, banning $n$ at $t$.
\end{proof}

Write $m := n + 1$ and partition $\mathbb{N}$ into blocks $t = q m + r$ ($q = \lfloor t/m \rfloor$, $0 \le r < m$). By Lemma~\ref{lem:first-clock}, column $r = 0$ holds Symbol~$1$ ($n$). For $n \ge 1$, define $\operatorname{occ}_2(n; q, r) :\Longleftrightarrow (q \bmod m) < n \;\wedge\; r = 1 + (q \bmod m)$.

\begin{proposition}[Pure periodicity of the two-symbol projection]\label{prop:proj2-per}
For every $n \ge 1$ and every $t \in \mathbb{N}$,
\[
  \operatorname{rowProj}(n, 2, t + (n + 1)^2) = \operatorname{rowProj}(n, 2, t).
\]
\end{proposition}

\begin{proposition}[Minimal period of the $2$-projection]\label{prop:proj2-least}
For every $n \ge 1$, the period $(n + 1)^2$ satisfies $\operatorname{IsLeastEventualPeriod}(\operatorname{rowProj}(n, 2),\allowbreak (n + 1)^2)$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:proj2-per} and~\ref{prop:proj2-least}]
Strong induction on $t = qm + r$ yields $a_n(t) = n + 1 \iff \operatorname{occ}_2(n; q, r)$ ($r = 0$ holds $n$). At $q \bmod m = 0$, either $t = 1$ or row $q - 1$ ($\equiv n$) is empty while $(q-2)m + n$ lies $> n + 1$ before $qm + 1$, placing $n + 1$ at $r = 1$. For $1 \le \rho := (q \bmod m) < n$, block $q - 1$ puts $n + 1$ at $(q-1)m + \rho$, banning $1 \le r \le \rho$ and leaving $r = \rho + 1$. When $q \bmod m = n$, $(q-1)m + n = qm - 1$ bans all $1 \le r \le n$. Dependence on $(q \bmod m, r)$ proves period $m^2$, while $m \mid P$ and empty row $q \bmod m = n$ force minimality $P = m^2$.
\end{proof}

We deduce odd departure from Proposition~\ref{prop:proj2-per}.

\begin{proposition}[Departure at $i = 2$ for odd $n \ge 3$]\label{prop:odd-depart}
For every odd integer $n \ge 3$ and every aligned periodic multiple $Q$ of $a_n$, $a_n(Q + 2) \neq n + 2$.
\end{proposition}

\begin{proof}
Assume $a_n(Q + 2) = n + 2$; set $m = n + 1 = 2h$ ($h \ge 2$), $D = n + 3 = m + 2$, and shift in the tail to $Q' = m^2 K > (h+1)D$ with $a_n(Q' + 2) = n + 2$ (Proposition~\ref{prop:proj2-least}, Lemma~\ref{lem:period-dvd}). Whenever $a_n(u) = n + 2$ and $a_n(u - 1) > n + 2$, $[u-(n+2), u-1]$ is free of $n + 2$ yet $[u-D, u-2]$ must hold $n + 2$, forcing $a_n(u - D) = n + 2$. At $Q' - 1 = m(mK - 1) + (m - 1)$, $r \neq 0$, $(mK - 1) \bmod m = n$, and $Q' + 2$ exclude $\{n, n+1, n+2\}$; in $[Q'-D, Q'-2]$, $Q'+2$ bans $[Q'-m+1, Q'-2]$, $Q'-m$ holds $n$, and $Q'-m-1 = m(mK-2)+(m-1)$ holds $n+1$ ($\operatorname{occ}_2$), forcing $a_n(Q' - D) = n + 2$. Inductively ($1 \le j < h$), $u - 1 = m(mK - j - 1) + (m - 2j - 1)$ ($u := Q' - j D$) avoids $r = 0$, $\operatorname{occ}_2$ ($m - j \neq m - 2j - 1$), and $n + 2$, reaching $j = h$, where $Q' - hD = m(mK - h - 1)$ has $a_n(Q' - hD) = n \neq n + 2$ (Lemma~\ref{lem:first-clock}), a contradiction.
\end{proof}

\subsection{Third clock for even \texorpdfstring{$n = 2h$}{n = 2h}, and departure for \texorpdfstring{$3 \nmid n$}{3 not dividing n}}\label{sec:even-non3}

Let $n = 2h$ ($h \ge 1$) be even, so $m = 2h + 1$ is odd. Set $h_1 := h + 1$, $R_3 := m h_1$, $q_R := q \bmod R_3$, $b := \lfloor q_R / h_1 \rfloor \in \{0, \dots, m - 1\}$, and $j := q_R \bmod h_1 \in \{0, \dots, h\}$, and define $\operatorname{occ}_3(h; q, r) :\Longleftrightarrow j < h \;\wedge\; r = 1 + 2j + \mathbf{1}_{\{b \text{ even} \;\wedge\; b \le 2j\}}$. Thus Symbol~$3$ advances by $+2$ per row across $0 \le j < h$ (skipping $j = h$), shifted by $+1$ once $b \le 2j$ for even $b$ to dodge $\operatorname{occ}_2$.

\begin{proposition}[Pure periodicity of the three-symbol projection]\label{prop:proj3-per}
For every $h \ge 1$ and every $t \in \mathbb{N}$,
\[
  \operatorname{rowProj}(2h, 3, t + (2h + 1)^2 (h + 1)) = \operatorname{rowProj}(2h, 3, t).
\]
\end{proposition}

\begin{proposition}[Minimal period of the $3$-projection]\label{prop:proj3-least}
For every $h \ge 1$, the period $(2h + 1)^2 (h + 1)$ satisfies $\operatorname{IsLeastEventualPeriod}(\operatorname{rowProj}(2h, 3), (2h + 1)^2 (h + 1))$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:proj3-per} and~\ref{prop:proj3-least}]
We establish $a_{2h}(t) = 2h + 2 \iff \operatorname{occ}_3(h; q, r)$ by strong induction on $t = qm + r$. In row $j = h$, Symbol~$3$ from $(b, h-1)$ sits at residue $\ge 2h - 1$, banning distance $\le 2h + 2$ across all $r \le 2h$. Across empty row $(b-1, h)$, row $(b, 0)$ sits at distance $\ge 2h + 3$. For $b = 2c$ even, $q \equiv c + j \pmod{2h+1}$ places $\operatorname{occ}_2$ at $1 + c + j$, shifting $1 + 2j$ by $+1$ if and only if $j \ge c$ ($b \le 2j$), whereas odd $b$ avoids collision. Hence period $P_3(2h) = m R_3 = (2h+1)^2 (h+1)$ holds, and minimality follows from $m^2 \mid P$ (Proposition~\ref{prop:proj2-least}), $\gcd(m, h_1) = 1$, and preservation of the empty row $j = h$ ($h_1 \mid P$).
\end{proof}

\begin{proposition}[Departure at $i = 3$ for even $n \ge 4$ with $3 \nmid n$]\label{prop:even-non3-depart}
For every even $n \ge 4$ with $3 \nmid n$ and every aligned periodic multiple $Q$ of $a_n$, $a_n(Q + 3) \neq n + 3$.
\end{proposition}

\begin{proof}
Set $n = 2h$ ($h \ge 2$), $m = 2h + 1$, $h_1 = h + 1$, $R_3 = m h_1$, $P_3 = m R_3$, and $D = m + 3 = n + 4$; assuming $a_n(Q + 3) = n + 3$, shift to $Q' = P_3 K > (h+2)D + P_3$ ($K \ge 1$) with $a_n(Q' + 3) = n + 3$. For $1 \le j \le h$, $Q' - j(m+2) = m(R_3 K - j - 1) + (m - 2j)$ has quotient $\equiv h_1(m-1) + (h-j) \pmod{R_3}$ (even block $b = 2h > 2(h-j)$, $\delta = 0$), so $\operatorname{occ}_3$ gives $a_n(Q' - j(m+2)) = n + 2$. At $Q' - 1$, residue $m-1$, quotient $m-1$, empty row $h$, and $Q' + 3$ exclude $\{n, \dots, n+3\}$; in $[Q'-D, Q'-2]$, $Q'+3$ bans $[Q'-m+1, Q'-2]$ while $Q'-m, Q'-m-1, Q'-m-2$ hold $n, n+1, n+2$, forcing $a_n(Q'-D) = n+3$. At $u = Q' - j D$ ($1 \le j \le h$), $u - 1$ has quotient/residue $(R_3 K - j - 1, m - 3j - 1)$ (if $3j + 1 \le m$) or $(R_3 K - j - 2, 2m - 3j - 1)$; $3 \nmid n$ forbids $3j + 1 = m$, $\operatorname{occ}_2$ misses, $Q' - j(m+2)$ bans $n+2$, and $u$ bans $n+3$, stepping to $j = h + 1$, where $Q' - (h+1)D = m(R_3 K - h - 3) + (h - 1)$ matches $\operatorname{occ}_2$ ($n + 1 \neq n + 3$), a contradiction.
\end{proof}

\subsection{Purely algebraic fourth clock for \texorpdfstring{$6 \mid n$}{6 dividing n}}\label{sec:fourth}

When $6 \mid n$, write $n = 6k$ ($k \ge 1$), $m = 6k + 1$, $h_1 = 3k + 1$, $c_1 := 2k + 1$, and $P_4(6k) := m^2 h_1 c_1 = (6k+1)^2 (3k+1)(2k+1)$. Because Symbol~$4$ ($6k + 3$) bans distance $6k + 3$, steps advance by $\ge m + 3$ ($\Delta q = +1$, $\Delta r = +3$). Grouping $c_1$ rows per block $c_1 g \le q < c_1(g + 1)$ ($i = q \bmod c_1 \in \{0, \dots, 2k\}$), row $i = 2k$ is skipped since $3(2k-1) + 3 = 6k < m$ keeps distance $\le 6k+3$ across it; each active row $0 \le i < 2k$ puts Symbol~$4$ at residue $3i + v_i$ ($\operatorname{schedOff}(k, g, i) := v_i \ge 1$).

Write $\operatorname{occ}_2(k; q, r)$ and $\operatorname{occ}_3(k; q, r)$ for Symbols~$2, 3$ on $n = 6k$. Slot $(i, v)$ in residue group $g$ ($q = c_1 g$) is \emph{hit} ($\operatorname{hit}(k, q, i, v)$) if $i < 2k$ and $\operatorname{occ}_2(k; q+i, 3i+v) \vee \operatorname{occ}_3(k; q+i, 3i+v)$. From carry $v_{-1} = c \ge 1$, active rows $0 \le i < 2k$ pick the least unhit $v_i \ge v_{i-1}$, exiting with $\operatorname{carry}(k, g, c) := \max(1, v_{2k-1} - 1)$ ($\operatorname{pre}(0) = 1$, $\operatorname{pre}(g+1) = \operatorname{carry}(k, g, \operatorname{pre}(g))$); at most two consecutive offsets are hit per row.

Moreover $v_i \le 3$ globally: jumping $1 \to 4$ in one group requires hits $\langle 1,2,3\rangle$, while carry~$2$ (after $\langle 1,2\rangle$) hitting~$4$ requires $\langle 2,3\rangle$. As Symbols~$2, 3$ have slopes $1, 2 \neq 3$, any adjacent pair $\langle 1,2\rangle$ or $\langle 2,3\rangle$ alternates between Symbols~$2$ and~$3$, giving incompatible strips in $q \bmod (3k+1)$ and $q \bmod (6k+1)$ (refuting $\langle 1,2,3\rangle$), while $\gcd(2k+1, 3k+1) = 1$ shifts $q' = q + 2k + 1$ outside the $\langle 2,3\rangle$ strip, maintaining $\operatorname{pre}(g) \in \{1, 2\}$ and $1 \le v_i \le 3$.

\begin{proposition}[Pure periodicity of the four-symbol projection]\label{prop:proj4-per}
For every $k \ge 1$ and every $t \in \mathbb{N}$,
\[
  \operatorname{rowProj}(6k, 4, t + (6k + 1)^2 (3k + 1) (2k + 1)) = \operatorname{rowProj}(6k, 4, t).
\]
\end{proposition}

\begin{proposition}[Minimal period of the $4$-projection]\label{prop:proj4-least}
For every $k \ge 1$, the period $(6k + 1)^2 (3k + 1) (2k + 1)$ satisfies $\operatorname{IsLeastEventualPeriod}(\operatorname{rowProj}(6k, 4), (6k + 1)^2 (3k + 1) (2k + 1))$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:proj4-per} and~\ref{prop:proj4-least}]
Once $v_i \in \{1, 2, 3\}$ and $\operatorname{pre}(g) \in \{1, 2\}$, $\operatorname{carry}(k, g, 1) = \operatorname{carry}(k, g, 2) = 1$ resets at $q \equiv 0 \pmod{m h_1}$, proving period $P_4(6k) = m^2 h_1 c_1$. Conversely, $P_3(6k) = m^2 h_1 \mid P$ (Proposition~\ref{prop:proj3-least}), and the skipped rows $i = 2k$ ($q \bmod c_1 = 2k$) force $c_1 \mid (P / m)$ as $\gcd(m h_1, c_1) = 1$, so $P = P_4(6k)$.
\end{proof}

\begin{lemma}[Four opening terms survive when $6 \mid n$]\label{lem:open-four}
For every $k \ge 1$, every aligned periodic multiple $Q$ of $a_{6k}$, and every $0 \le s < 4$, $a_{6k}(Q + s) = 6k + s$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:opening-run}, $a_{6k}(s) = 6k + s < 6k + 4$ for $s < 4$. By Proposition~\ref{prop:proj4-least} and Lemma~\ref{lem:period-dvd}, $P_4(6k) \mid L(6k) \mid Q$, so Proposition~\ref{prop:proj4-per} gives $a_{6k}(Q + s) = \operatorname{rowProj}(6k, 4, Q + s) = \operatorname{rowProj}(6k, 4, s) = 6k + s$.
\end{proof}

\subsection{Single-group departure for \texorpdfstring{$n \equiv 6 \pmod{12}$}{n = 6 (mod 12)}}\label{sec:six-mod-twelve}

\begin{proposition}[Departure at $i = 4$ for $n = 6k$ with $k$ odd]\label{prop:six-mod-twelve}
For every odd integer $k \ge 1$ and every aligned periodic multiple $Q$ of $a_{6k}$, $a_{6k}(Q + 4) \neq 6k + 4$.
\end{proposition}

\begin{proof}
Suppose $a_{6k}(Q + 4) = 6k + 4$. By Prop.~\ref{prop:proj4-least} and Lem.~\ref{lem:period-dvd}, $P_4(6k) \mid Q$. Set $m = 6k + 1$, $h_1 = 3k + 1$, $c_1 = 2k + 1$, $R_4 = m h_1 c_1$, $E = 6k + 5 = m + 4$, and $t_0 := Q + L(6k) = m q_0$ ($R_4 \mid q_0$, $q_0 \ge R_4$), so $a_{6k}(t_0 + 4) = 6k + 4$. At $t_0 - 1 = m(q_0 - 1) + (m - 1)$, $r = m - 1$ excludes~$1$, empty row $(q_0 - 1) \bmod m = m - 1$ excludes~$2$, $(q_0 - 1) \bmod h_1 = 3k$ excludes~$3$, $(q_0 - 1) \bmod c_1 = 2k$ excludes~$4$, and $t_0 + 4$ excludes~$5$. On $[t_0 - E, t_0 - 2]$, $t_0 + 4$ bans $[t_0 - m + 1, t_0 - 2]$, while $t_0 - m, \dots, t_0 - m - 3$ hold Symbols~$1$--$4$ ($\operatorname{schedOff} = 1$), forcing $a_{6k}(t_0 - E) = 6k + 4$.

For $1 \le j \le 3k + 1$, $(t_0 - jE) - 1 \bmod m$ is $m-(4j+1)$, $2m-(4j+1)$, or (at $j = 3k + 1$) $m-3$. Since $k$ is odd ($m \equiv 3$, $2m \equiv 2 \pmod 4$), $4j + 1 \not\equiv 0 \pmod m$ avoids~$1$, and $\operatorname{occ}_2$ is excluded ($3j = -1$, $m = 3j$, or $k = 0$ is impossible). For $1 \le j \le 3k$, $\operatorname{occ}_3$ at $t_0 - j(6k+3)$ (distance $2j+1 \le 6k+1 < 6k+2$ ahead) bans $6k+2$ at $(t_0 - jE) - 1$; at $j = 3k + 1$, $(t_0 - (3k+1)E) - 1 = m(q_0 - 3k - 4) + (m - 3)$ puts row $q_0 - 3k - 4$ in odd block $b = m - 2$, $j_{\text{row}} = 3k - 2$, placing $\operatorname{occ}_3$ at $1 + 2(3k-2) = m - 4 \neq m - 3$. Moreover $1 \le \operatorname{schedOff} \le 3$ forces $3i + \operatorname{schedOff} \neq r$ ($r - 3i \in \{-j, 6k + 4 - j, 1 - j, 3k + 4\}$ or skipped $i = 2k$), stepping to $j = 3k + 2$. Yet $t_0 - (3k + 2)E = m(q_0 - 3k - 5) + (6k - 5)$ hits $\operatorname{occ}_3$ at odd block $b = 6k - 1$, $j_{\text{row}} = 3k - 3$, giving $6k + 2 \neq 6k + 4$.
\end{proof}

\subsection{Negative corridor and dual-envelope merger for \texorpdfstring{$n = 12k$ ($k \ge 3$)}{n = 12k (k >= 3)}}\label{sec:twelve-k}

Assume $n = 12k$ ($k \ge 3$), so $m = 12k + 1$, $h_1 = 6k + 1$, $c_1 = 4k + 1$, $E = 12k + 5$, and $P_4(12k) = m^2 h_1 c_1$. Section~\ref{sec:six-mod-twelve}'s chain fails here because $m \equiv 1 \pmod 4$ lets $j = 3k$ hit $4j + 1 = m$ (Symbol~$1$). Instead, inside $[-P_4(12k), -1]$, two backward $E$-trajectories against the $4$-symbol occupancy oracle $\operatorname{occ}_4(k, x) :\Longleftrightarrow \operatorname{rowProj}(12k, 4, x \bmod P_4(12k)) > 0$ coalesce inside a $30k$-group negative corridor.

Write $R = m h_1$, $P_4(12k) = R c_1 m$, and index the final $30k$ groups by $g = R - s$ ($1 \le s \le 30k$, rows $q = (R - s)c_1 + i$, $0 \le i < 4k$). Writing $s = 3p + \rho$ ($\rho = s \bmod 3$, $p = \lfloor s/3 \rfloor$), lower-symbol hits become piecewise-linear in $(k, p, \rho, i)$, yielding $15$ parametric regimes plus anchor $s = 30k$ ($16$ rows in Table~\ref{tab:corridor}) for $v_{\text{corr}}(k, s, i) \in \{1, 2, 3\}$ and incoming carry $\operatorname{pre}(R - s) \in \{1, 2\}$.

\begin{table}[htbp]
  \centering
  \caption{The $16$ closed-form regimes of the fourth-symbol negative corridor ($n = 12k$, $k \ge 3$, $1 \le s \le 30k$, $s = 3p + \rho$). Group sweep equality and carry transitions hold uniformly across $k \ge 3$ and are confirmed computationally for $k = 3, 4$ in \texttt{compute.py}.}
  \label{tab:corridor}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}r c l l p{0.54\textwidth}@{}}
    \hcstoprule
    \# & $\rho$ & Block $p = \lfloor s/3 \rfloor$ & $\operatorname{pre}(R-s)$ & Fourth-symbol offset $v_{\text{corr}}(k, s, i)$ for active rows $0 \le i < 4k$ \\
    \midrule
    \valtable{corridor_regimes}
    \hcsbottomrule
  \end{tabular}
\end{table}

\begin{proposition}[Departure at $i = 4$ for $n = 12k$, $k \ge 3$]\label{prop:twelve-k}
For every integer $k \ge 3$ and every aligned periodic multiple $Q$ of $a_{12k}$, $a_{12k}(Q + 4) \neq 12k + 4$.
\end{proposition}

\begin{proof}
At $s = 30k$, carries $\operatorname{pre} \in \{1, 2\}$ merge to~$1$, anchoring Table~\ref{tab:corridor} on $1 \le s < 30k$. Using $4$-group blocks $Q_g = -g(3k + 1)$ ($g = 4t + r$, $0 \le r \le 3$), set $\operatorname{BStep}_k(x) := \max\{b \le x - E : \neg \operatorname{occ}_4(k, b)\}$, $L_j = \operatorname{BStep}_k^j(-1)$, $R_j = \operatorname{BStep}_k^j(4)$. Assuming $a_{12k}(Q + 4) = 12k + 4$ at aligned $Q'$ ($P_4(12k) \mid Q'$), trace backward Symbol~$5$ occurrences $u_j$ from $u_0 = Q' + 4$ ($u_{j+1}$ the immediate predecessor $< u_j$, so $u_{j+1} \le u_j - E$). Inside $[-(30k-1)c_1 m, -1]$, induction keeps $Q' + L_j < u_j \le Q' + R_j$ ($0 \le j \le J(k)$): $(Q' + L_{j+1}, Q' + L_j - E] \subset \operatorname{occ}_4$ implies $u_{j+1} \le Q' + L_{j+1}$ would leave Symbol~$5$ unbanned at open slot $Q' + L_j < u_j$, while $u_{j+1} > Q' + R_{j+1}$ would enter $(Q' + R_{j+1}, Q' + R_j - E] \subset \operatorname{occ}_4$. For $k \in \{3, 4, 5\}$, finite execution gives $L_{J(k)} = R_{J(k)}$ (Section~\ref{sec:finite}).

For $k \ge 6$, write $k = 2m_{\mathrm{par}} + p$ ($p \in \{0, 1\}$, $m_{\mathrm{par}} \ge 3$; Tables~\ref{tab:terminal}--\ref{tab:oddregimes} write $m$ for $m_{\mathrm{par}}$) and $X := -(36k + 7)(3k + 1)(12k + 1) - 1$:
(1)~Monotonicity keeps $L_j \le R_j$.
(2)~Upper-envelope induction keeps $R_j$ offsets $\le +4$ under $\operatorname{BStep}_k^{3k}$ ($0 \le g < 36k + 3$, since the first $\operatorname{BStep}_k$ from $+4$ hits Symbol~$1$), and $g = 36k + 3, \dots, 36k + 6$ (Table~\ref{tab:terminal}) give $R_{J(k)} \le X$.
(3)~2D Fourier--Motzkin elimination over $(m_{\mathrm{par}}, t) \in \mathbb{Z}^2$ tracks $L_j$ across $34$ even-$k$ regimes (Table~\ref{tab:evenregimes}) and $\val{regimes_odd}$ odd-$k$ regimes (Table~\ref{tab:oddregimes}), reaching $L_{J(k)} = X$ at $t = 18m_{\mathrm{par}} + 1 + 9p$ inside the corridor ($12k^2 - 31k - 9 \ge 0$). Pinching $R_{J(k)} \le L_{J(k)} \le R_{J(k)}$ yields $L_{J(k)} = R_{J(k)} = X$, contradicting $Q' + X < u_{J(k)} \le Q' + X$.
\end{proof}

\begin{table}[htbp]
  \centering
  \caption{Terminal upper-envelope collapse groups $g \in \{36k+3, 36k+4, 36k+5, 36k+6\}$ giving $R_{J(k)} \le -(36k+7)(3k+1)(12k+1) - 1$ ($k = 2m_{\mathrm{par}} + p$, $m_{\mathrm{par}} \ge 3$; columns abbreviate $m_{\mathrm{par}}$ as $m$). Hit lists give $j \in [1, 3k]$ and symbols.}
  \label{tab:terminal}
  \scriptsize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}l l c l l p{0.40\textwidth}@{}}
    \hcstoprule
    Parity & Block $t$ & $r$ & Group $g$ & Offset shift & Hitting steps $j$ and symbols $[\mathrm{lbls}]$ \\
    \midrule
    \valtable{terminal_groups}
    \hcsbottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{All $34$ certified even-$k$ left-path regimes ($k = 2m$, $m \ge 3$, $t \in [c_a m + d_a, c_b m + d_b]$) stepping $L_0 = -1$ to $L_{J(k)} = -(36k+7)(3k+1)(12k+1) - 1$. Offsets list $d_0, d_1, d_2, d_3 \to d_4$.}
  \label{tab:evenregimes}
  \scriptsize
  \setlength{\tabcolsep}{2.5pt}
  \begin{tabular}{@{}r l l p{0.54\textwidth}@{}}
    \hcstoprule
    \# & Block $t$ & Offsets ($r=0..3 \to \text{exit}$) & Hit positions $j(m, t)$ and symbols $[\mathrm{lbls}]$ \\
    \midrule
    \valtable{even_regimes}
    \hcsbottomrule
  \end{tabular}
\end{table}

\begin{table}[htbp]
  \centering
  \caption{All $\val{regimes_odd}$ certified odd-$k$ left-path regimes ($k = 2m + 1$, $m \ge 3$, $t \in [c_a m + d_a, c_b m + d_b]$) stepping $L_0 = -1$ to $L_{J(k)} = -(36k+7)(3k+1)(12k+1) - 1$. Offsets list $d_0, d_1, d_2, d_3 \to d_4$.}
  \label{tab:oddregimes}
  \scriptsize
  \setlength{\tabcolsep}{2.5pt}
  \begin{tabular}{@{}r l l p{0.54\textwidth}@{}}
    \hcstoprule
    \# & Block $t$ & Offsets ($r=0..3 \to \text{exit}$) & Hit positions $j(m, t)$ and symbols $[\mathrm{lbls}]$ \\
    \midrule
    \valtable{odd_regimes}
    \hcsbottomrule
  \end{tabular}
\end{table}

\begin{figure}[tbp]
  \centering
  \includegraphics[width=0.58\textwidth]{figures/residue_departures.png}
  \caption{(a)~First $\val{row12_grid_terms}$ entries of $a_{12}$ on width $m = 13$ ($91$ rows): Symbols~$12$--$15$ form a periodic four-symbol scaffold ($\ge 16$ light grey). (b)~Projection sweep over $34$ rows ($3 \le n \le 36$) confirming all departure regimes (rows $1, 2$ pure). (c)~Aligned cycle at least period $P_4(12) = \val{p4_12}$ replaying $12$--$16$ before departing to $18 \neq 17$ at $s_0(12) = 5$.}
  \label{fig:regimes}
\end{figure}

\subsection{Finite base cases \texorpdfstring{$n \in \{12, 24, 36, 48, 60\}$}{n in {12, 24, 36, 48, 60}} and assembly of the Main Theorem}\label{sec:finite}

For $k \in \{3, 4, 5\}$ ($n \in \{36, 48, 60\}$), $\operatorname{BStep}_k$ from $-1$ and $+4$ on $\operatorname{occ}_4(k, \cdot)$ merges after $J(k) = 3k(36k+7)$ steps at $(k, J(k), t_{\text{merge}}) = (3, \val{k3_merge_steps}, \val{k3_merge_time})$, $(4, \val{k4_merge_steps}, \val{k4_merge_time})$, $(5, \val{k5_merge_steps}, \val{k5_merge_time})$. For $n = 24$, $\operatorname{BStep}_2$ ($P_4(24) = \val{p4_24}$) takes $\val{n24_b5_steps}$ steps to $\val{n24_b5_time} > -P_4(24)$, eliminating Symbol~$5$ ($28$) at phase~$4$.

\begin{proposition}[Departure at $i = 4$ for $n = 24$]\label{prop:twentyfour}
For every aligned periodic multiple $Q$ of $a_{24}$, $a_{24}(Q + 4) \neq 28$.
\end{proposition}

\begin{proposition}[Survival of fifth opening term for $n = 12$]\label{prop:twelve-fifth}
For every aligned periodic multiple $Q$ of $a_{12}$, $a_{12}(Q + 4) = 16$.
\end{proposition}

\begin{proposition}[Departure at $i = 5$ for $n = 12$]\label{prop:twelve-no-sixth}
For every aligned periodic multiple $Q$ of $a_{12}$, $a_{12}(Q + 5) \neq 17$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:twentyfour}, \ref{prop:twelve-fifth}, and~\ref{prop:twelve-no-sixth}]
For Prop.~\ref{prop:twentyfour}, the $\val{n24_b5_steps}$-step $\operatorname{BStep}_2$ merge at $\val{n24_b5_time} > -P_4(24)$ forces $a_{24}(Q + 4) \neq 28$ by the same squeezing argument. For Prop.~\ref{prop:twelve-fifth} ($n = 12$, $P_4(12) = \val{p4_12} = 13^2 \cdot 7 \cdot 5$), forward placement of Symbol~$5$ ($16$) from $t = 4$ takes $\val{n12_sym5_uses}$ steps to $\val{n12_sym5_return} = P_4(12) + 4$; order preservation on $[0, P_4(12) - 1]$ locks every aligned $Q$, giving $a_{12}(Q + 4) = 16$ and pure $P_4(12)$-periodicity of $\operatorname{rowProj}(12, 5)$. For Prop.~\ref{prop:twelve-no-sixth}, backward stepping of~$17$ on the $P_4(12)$-periodic five-symbol occupancy $\operatorname{occ}_5$ ($a_{12}(x) < 17$) merges after $5$ steps at $\val{n12_b6_time} > -P_4(12)$, yielding $a_{12}(Q + 5) \neq 17$ by the same squeezing argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, Corollary~\ref{cor:lnd}, and Proposition~\ref{prop:expected-lnd}]
Lemma~\ref{lem:aligned-exists} supplies an aligned multiple $Q$, and Lemma~\ref{lem:opening-run} gives $a_n(i) = n + i$ ($0 \le i \le n$). Partition $n \ge 3$ into four regimes:
(i)~$n = 12$: Lemma~\ref{lem:open-four}, Prop.~\ref{prop:twelve-fifth}, and Prop.~\ref{prop:twelve-no-sixth} give $\operatorname{HasDepartureIndex}(12, 5)$.
(ii)~$n$ odd: Props.~\ref{prop:proj2-per}, \ref{prop:proj2-least}, \ref{prop:odd-depart}, and Lemma~\ref{lem:period-dvd} give $\operatorname{HasDepartureIndex}(n, 2)$.
(iii)~$n$ even, $3 \nmid n$: Props.~\ref{prop:proj3-per}, \ref{prop:proj3-least}, \ref{prop:even-non3-depart}, and Lemma~\ref{lem:period-dvd} give $\operatorname{HasDepartureIndex}(n, 3)$.
(iv)~$6 \mid n$, $n \neq 12$ ($n = 6k$): Lemma~\ref{lem:open-four} and Props.~\ref{prop:six-mod-twelve} ($k$ odd), \ref{prop:twentyfour} ($k = 4$), and~\ref{prop:twelve-k} ($k = 2k'$, $k' \ge 3$) give $\operatorname{HasDepartureIndex}(n, 4)$.
In particular, pure periodicity ($Q = 0$) fails at $s_{\exp}(n)$ (extending \texttt{not\_\allowbreak{}purely\_\allowbreak{}periodic} in~\cite{levzzzlean}). Finally, $m(n) = 2 \iff 2 \nmid n$, $m(n) = 3 \iff 2 \mid n \wedge 3 \nmid n$, and $m(n) \ge 4 \iff 6 \mid n$ give $s_{\exp}(n) = \min(m(n), 4)$ ($n \neq 12$), proving Proposition~\ref{prop:expected-lnd} and Corollary~\ref{cor:lnd}.
\end{proof}

\section{Exact Computation and Empirical Confirmation}\label{sec:comp}

All \texttt{compute.py} checks match the Lean~4 snapshot ($17$ modules, $\val{lean_total_lines}$ lines, zero \texttt{sorry}): greedy rows $3 \le n \le 12$ ($10$ rows, Table~\ref{tab:rows3to12}, Fig.~\ref{fig:regimes}); (1)~$3 \le n \le 36$ sweep ($3 \le K \le 6$, $s_{\text{proj}}(n) = s_{\exp}(n)$); (2)~$P_4(6k)$ ($k = 1..6$: $\val{p4_6}$, $\val{p4_12}$, $\val{p4_18}$, $\val{p4_24}$, $\val{p4_30}$, $\val{p4_36}$); (3)~corridor ($k = 3, 4$) and Tables~\ref{tab:terminal}--\ref{tab:oddregimes}; and (4)~mergers at $\val{n12_b6_time}$ ($n = 12$, $5$ steps), $\val{n24_b5_time}$ ($n = 24$, $\val{n24_b5_steps}$ steps), and $(k, J(k), t_{\text{merge}}) = (3, \val{k3_merge_steps}, \val{k3_merge_time}), (4, \val{k4_merge_steps}, \val{k4_merge_time}), (5, \val{k5_merge_steps}, \val{k5_merge_time})$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure} ($320$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $15$ of $15$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $30$ of $30$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 30/30 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($15$ definitions ($11$ core + $4$ supporting), $30$ theorem signatures), $28$ of $28$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/self-banning-rows-opening-run-departure}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Main Departure Law & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}departure\_\allowbreak{}index\_\allowbreak{}exact} \\
Corollary~\ref{cor:lnd}: Least non-divisor formulation & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}departure\_\allowbreak{}eq\_\allowbreak{}min\_\allowbreak{}least\penalty5000{}Non\penalty5000{}Divisor} \\
Proposition~\ref{prop:expected-lnd}: Arithmetic equivalence away from $12$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}expected\penalty5000{}Departure\_\allowbreak{}eq\_\allowbreak{}min\_\allowbreak{}least\penalty5000{}Non\penalty5000{}Divisor} \\
Lemma~\ref{lem:dep-unique}: Uniqueness & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}has\penalty5000{}Departure\penalty5000{}Index\_\allowbreak{}unique} \\
Lemma~\ref{lem:row-spec}: Specification correctness & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}self\penalty5000{}Banning\penalty5000{}Row\_\allowbreak{}spec} \\
Lemma~\ref{lem:row-unique}: Uniqueness of each row & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}is\penalty5000{}Self\penalty5000{}Banning\penalty5000{}Row\_\allowbreak{}unique} \\
Lemma~\ref{lem:opening-run}: Opening run & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}opening\_\allowbreak{}run} \\
Lemma~\ref{lem:upper-bound}: Quadratic upper bound & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\_\allowbreak{}upper\_\allowbreak{}bound} \\
Theorem~\ref{thm:eventual-periodic}: Eventual periodicity & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}eventually\_\allowbreak{}periodic} \\
Lemma~\ref{lem:period-dvd}: Divisibility of eventual periods & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}least\penalty5000{}Eventual\penalty5000{}Period\_\allowbreak{}dvd} \\
Lemma~\ref{lem:period-unique}: Least-period uniqueness & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}least\penalty5000{}Eventual\penalty5000{}Period\_\allowbreak{}unique} \\
Lemma~\ref{lem:aligned-exists}: Existence of aligned periodic multiples & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}exists\_\allowbreak{}aligned\_\allowbreak{}multiple} \\
Lemma~\ref{lem:aligned-eq}: Canonical tail invariance across aligned multiples & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}aligned\penalty5000{}Multiple\_\allowbreak{}eq} \\
Lemma~\ref{lem:row-one}: Pure periodicity of row $1$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\_\allowbreak{}one\_\allowbreak{}purely\_\allowbreak{}periodic} \\
Lemma~\ref{lem:row-two}: Pure periodicity of row $2$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\_\allowbreak{}two\_\allowbreak{}purely\_\allowbreak{}periodic} \\
Lemma~\ref{lem:first-clock}: First-symbol clock & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}first\_\allowbreak{}symbol\_\allowbreak{}iff} \\
Proposition~\ref{prop:proj2-per}: Pure periodicity of the two-symbol projection & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\penalty5000{}Proj\_\allowbreak{}two\_\allowbreak{}periodic} \\
Proposition~\ref{prop:proj2-least}: Minimal period of the $2$-projection & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\penalty5000{}Proj\_\allowbreak{}two\_\allowbreak{}least\_\allowbreak{}period} \\
Proposition~\ref{prop:proj3-per}: Pure periodicity of the three-symbol projection & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\penalty5000{}Proj\_\allowbreak{}three\_\allowbreak{}periodic} \\
Proposition~\ref{prop:proj3-least}: Minimal period of the $3$-projection & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\penalty5000{}Proj\_\allowbreak{}three\_\allowbreak{}least\_\allowbreak{}period} \\
Proposition~\ref{prop:proj4-per}: Pure periodicity of the four-symbol projection & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\penalty5000{}Proj\_\allowbreak{}four\_\allowbreak{}periodic} \\
Proposition~\ref{prop:proj4-least}: Minimal period of the $4$-projection & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}row\penalty5000{}Proj\_\allowbreak{}four\_\allowbreak{}least\_\allowbreak{}period} \\
Proposition~\ref{prop:odd-depart}: Departure at $i = 2$ for odd $n \ge 3$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}odd\_\allowbreak{}no\_\allowbreak{}third\_\allowbreak{}at\_\allowbreak{}aligned} \\
Proposition~\ref{prop:even-non3-depart}: Departure at $i = 3$ for even $n \ge 4$ with $3 \nmid n$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}even\_\allowbreak{}not\_\allowbreak{}div3\_\allowbreak{}no\_\allowbreak{}fourth\_\allowbreak{}at\_\allowbreak{}aligned} \\
Lemma~\ref{lem:open-four}: Four opening terms survive when $6 \mid n$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}aligned\penalty5000{}Multiple\_\allowbreak{}opening\_\allowbreak{}four} \\
Proposition~\ref{prop:six-mod-twelve}: Departure at $i = 4$ for $n = 6k$ with $k$ odd & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}six\_\allowbreak{}mod\_\allowbreak{}twelve\_\allowbreak{}no\_\allowbreak{}fifth} \\
Proposition~\ref{prop:twelve-k}: Departure at $i = 4$ for $n = 12k$, $k \ge 3$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}twelve\_\allowbreak{}k\_\allowbreak{}no\_\allowbreak{}fifth\_\allowbreak{}at\_\allowbreak{}aligned} \\
Proposition~\ref{prop:twentyfour}: Departure at $i = 4$ for $n = 24$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}twentyfour\_\allowbreak{}no\_\allowbreak{}fifth\_\allowbreak{}at\_\allowbreak{}aligned} \\
Proposition~\ref{prop:twelve-fifth}: Survival of fifth opening term for $n = 12$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}twelve\_\allowbreak{}fifth\_\allowbreak{}at\_\allowbreak{}aligned} \\*
Proposition~\ref{prop:twelve-no-sixth}: Departure at $i = 5$ for $n = 12$ & Lean kernel & \texttt{Self\penalty5000{}Banning\penalty5000{}Rows\penalty5000{}Opening\penalty5000{}Run\penalty5000{}Departure.\allowbreak{}twelve\_\allowbreak{}no\_\allowbreak{}sixth\_\allowbreak{}at\_\allowbreak{}aligned} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work, Scope Boundaries, and Open Questions}\label{sec:prior}

\subsection*{Prior work and positioning}
Weinstein introduced OEIS~A398589~\cite{oeisA398589} alongside A399708~\cite{oeisA399708} and A399709~\cite{oeisA399709} (Cestnik's A364447~\cite{oeisA364447} gives row~$1$), noting pure periodicity for $n \le 2$ and Martin~Fuller's verification up to $n = 100$. In \texttt{open-\allowbreak{}problems-\allowbreak{}lean}~\cite{levzzzlean}, \texttt{initial\_\allowbreak{}ramp} (Lemma~\ref{lem:opening-run}), \texttt{row\_\allowbreak{}bounded} (Lemma~\ref{lem:upper-bound}), \texttt{minimum\_\allowbreak{}iff} (Lemma~\ref{lem:first-clock}), \texttt{block\_\allowbreak{}second\_\allowbreak{}iff} (Prop.~\ref{prop:proj2-per}, residue~$1$), \texttt{row\_\allowbreak{}le\_\allowbreak{}four\_\allowbreak{}mul} ($a_n(t) \le 4n$), \texttt{square\_\allowbreak{}dvd\_\allowbreak{}period} ($(n+1)^2 \mid L(n)$), \texttt{pure\_iff} ($n \le 2$), \texttt{not\_\allowbreak{}purely\_\allowbreak{}periodic} ($n \ge 3$), and \texttt{no\_\allowbreak{}late\_\allowbreak{}ramp} ($s_0(n) \le n$) are formalized; separately, \texttt{trureturing}~\cite{trureturing} proved eventual periodicity, leaving exact $s_0(n)$ ($n \ge 3$) open. Shifting $v \ge n$ to colour $v - n + 1$ also gives greedy first-fit $S_n$-packing colourings~\cite{goddardxu2012,bresar2020,gozupek2024} on $P_\infty^+$ ($S_n = (n, n+1, \dots)$) using $\max a_n - n + 1$ colours ($\val{row3_colours}$ at $n = 3$, $\max a_3 = 10$; $10$ at $n = 4$, $\max a_4 = 13$; $\val{row12_colours}$ at $n = 12$, $\max a_{12} = \val{row12_max}$), within Bre\v{s}ar et al.'s $\chi_{S_n}(P_\infty^+) \le 2n + 3$~\cite[Proposition~7.9]{bresar2020} for $3 \le n \le 12$ (quoted only for scale).

\subsection*{Scope of formal verification and open questions}
All \valratio{lean_compared_ratio} compared statements hold in pure Lean~4~\cite{lean4} ($17$ modules, $\val{lean_total_lines}$ lines, axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound} only, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, plus $\val{sanity_theorems}$ \texttt{Sanity.lean} checks covering the $28$ tracked hypothesis-satisfiability checks and definition tests): $15$ core main results (Theorem~\ref{thm:main}, Corollary~\ref{cor:lnd}, and the $13$ clock and departure propositions; $6$ statements summarized in the abstract) plus $15$ definitional and prior-known supporting lemmas. Three prose computations sit outside that interface: (1)~first-merge optimality of $J(k)$ ($k = 3, 4, 5$, \mbox{\texttt{compute.py}}); (2)~Symbol~$16$ frequency ($\val{n12_sym5_uses}$ uses per $P_4(12)$ period); and (3)~Table~\ref{tab:rows3to12}'s $L(n), T_0(n)$ (e.g.\ $L(6) = \val{row6_period} > P_4(6)$ vs $L(12) = P_4(12)$) and least period of $\operatorname{rowProj}(12, 5)$. Open problems: closed forms for $L(n)$ or $T_0(n)$, first-merge optimality $J(k) = n(3n+7)/4$ ($k \ge 3$), and tightening $a_n(t) \le 4n$~\cite{levzzzlean}.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and AI Disclosure}\label{sec:data}

Lean~4.35 formalization sources, Python verification scripts (\mbox{\texttt{compute.py}}), JSON data, and figure scripts are archived at \url{https://mathdiscoveries.org/results/self-banning-rows-opening-run-departure}. Exact sequence checks can be reproduced independently from Box~1 or by building the standalone Lean~4 library.

\noindent\textbf{Use of AI.} AI systems discovered the proof architecture (negative corridor and $34$- and $\val{regimes_odd}$-regime backward elimination), generated the Lean~4.35 formalization and $2$D Fourier--Motzkin engine, and drafted this manuscript. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{k3_merge_steps}{1035}{%
  \ifstrequal{#1}{k3_merge_time}{-42{,}551}{%
  \ifstrequal{#1}{k4_merge_steps}{1812}{%
  \ifstrequal{#1}{k4_merge_time}{-96{,}188}{%
  \ifstrequal{#1}{k5_merge_steps}{2805}{%
  \ifstrequal{#1}{k5_merge_time}{-182{,}513}{%
  \ifstrequal{#1}{lean_compared_ratio}{30 of 30}{%
  \ifstrequal{#1}{lean_total_lines}{12{,}132}{%
  \ifstrequal{#1}{n12_b6_time}{-92}{%
  \ifstrequal{#1}{n12_sym5_return}{5919}{%
  \ifstrequal{#1}{n12_sym5_uses}{341}{%
  \ifstrequal{#1}{n24_b5_steps}{468}{%
  \ifstrequal{#1}{n24_b5_time}{-13{,}651}{%
  \ifstrequal{#1}{p4_12}{5915}{%
  \ifstrequal{#1}{p4_18}{25{,}270}{%
  \ifstrequal{#1}{p4_24}{73{,}125}{%
  \ifstrequal{#1}{p4_30}{169{,}136}{%
  \ifstrequal{#1}{p4_36}{338{,}143}{%
  \ifstrequal{#1}{p4_6}{588}{%
  \ifstrequal{#1}{regimes_odd}{35}{%
  \ifstrequal{#1}{row12_colours}{27}{%
  \ifstrequal{#1}{row12_grid_terms}{1183}{%
  \ifstrequal{#1}{row12_max}{38}{%
  \ifstrequal{#1}{row2_double}{72}{%
  \ifstrequal{#1}{row3_colours}{8}{%
  \ifstrequal{#1}{row6_period}{1176}{%
  \ifstrequal{#1}{sanity_theorems}{73}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{k3_merge_steps}{one thousand thirty-five}{%
  \ifstrequal{#1}{k3_merge_time}{minus forty-two thousand five hundred fifty-one}{%
  \ifstrequal{#1}{k4_merge_steps}{one thousand eight hundred twelve}{%
  \ifstrequal{#1}{k4_merge_time}{minus ninety-six thousand one hundred eighty-eight}{%
  \ifstrequal{#1}{k5_merge_steps}{two thousand eight hundred five}{%
  \ifstrequal{#1}{k5_merge_time}{minus one hundred eighty-two thousand five hundred thirteen}{%
  \ifstrequal{#1}{lean_total_lines}{twelve thousand one hundred thirty-two}{%
  \ifstrequal{#1}{n12_b6_time}{minus ninety-two}{%
  \ifstrequal{#1}{n12_sym5_return}{five thousand nine hundred nineteen}{%
  \ifstrequal{#1}{n12_sym5_uses}{three hundred forty-one}{%
  \ifstrequal{#1}{n24_b5_steps}{four hundred sixty-eight}{%
  \ifstrequal{#1}{n24_b5_time}{minus thirteen thousand six hundred fifty-one}{%
  \ifstrequal{#1}{p4_12}{five thousand nine hundred fifteen}{%
  \ifstrequal{#1}{p4_18}{twenty-five thousand two hundred seventy}{%
  \ifstrequal{#1}{p4_24}{seventy-three thousand one hundred twenty-five}{%
  \ifstrequal{#1}{p4_30}{one hundred sixty-nine thousand one hundred thirty-six}{%
  \ifstrequal{#1}{p4_36}{three hundred thirty-eight thousand one hundred forty-three}{%
  \ifstrequal{#1}{p4_6}{five hundred eighty-eight}{%
  \ifstrequal{#1}{regimes_odd}{thirty-five}{%
  \ifstrequal{#1}{row12_colours}{twenty-seven}{%
  \ifstrequal{#1}{row12_grid_terms}{one thousand one hundred eighty-three}{%
  \ifstrequal{#1}{row12_max}{thirty-eight}{%
  \ifstrequal{#1}{row2_double}{seventy-two}{%
  \ifstrequal{#1}{row3_colours}{eight}{%
  \ifstrequal{#1}{row6_period}{one thousand one hundred seventy-six}{%
  \ifstrequal{#1}{sanity_theorems}{seventy-three}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{lean_compared_ratio}{30 of 30}{%
  \textbf{[MISSING RATIO: #1]}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{corridor_regimes}{%
    1 & $\rho=0$ & $1 \le p \le 4k+1$ & $1$ & $1$ \\
    2 & $\rho=0$ & $4k+2 \le p \le 6k$ & $1$ & $1$ if $i < 12k+3-2p$, else $2$ \\
    3 & $\rho=0$ & $6k+1 \le p \le 8k+1$ & $2^\dagger$ & $2$ ($^\dagger\mathrm{pre}{=}1$ at $p{=}6k{+}1$, where $i{=}0$ hits) \\
    4 & $\rho=0$ & $8k+2 \le p \le 10k$ & $1$ & $1$ if $i < 12k+1-p$, else $2$ \\
    5 & $\rho=1$ & $p = 0$ ($s=1$) & $1$ & $1$ \\
    6 & $\rho=1$ & $1 \le p \le 2k$ & $1$ & $1$ if $i < 4k-2p$, else $2$ \\
    7 & $\rho=1$ & $2k+1 \le p \le 4k$ & $1$ & $1$ if $i < 4k-p$, else $2$ \\
    8 & $\rho=1$ & $4k+1 \le p \le 6k+1$ & $1$ & $1$ \\
    9 & $\rho=1$ & $6k+2 \le p \le 8k+1$ & $1$ & $1$ if $i < 16k+2-2p$; $2$ if $< 10k-p$; else $3$ \\
    10 & $\rho=1$ & $8k+2 \le p \le 10k{-}1$ & $1$ & $1$ \\
    11 & $\rho=2$ & $0 \le p \le 2k$ & $1$ & $1$ \\
    12 & $\rho=2$ & $2k+1 \le p \le 4k$ & $1$ & $1$ if $i < 8k-2p$, else $2$ \\
    13 & $\rho=2$ & $4k+1 \le p \le 8k$ & $1$ & $1$ if $i < 8k-p$, else $2$ \\
    14 & $\rho=2$ & $p = 8k+1$ & $1$ & $1$ \\
    15 & $\rho=2$ & $8k+2 \le p \le 10k{-}1$ & $1$ & $1$ if $i < 20k+2-2p$, else $2$ \\
    16 & anchor & $s = 30k$ ($p=10k,\rho=0$) & $1$ & outgoing $\mathrm{carry}=1$ from any $\mathrm{pre}\in\{1,2\}$ \\
  }{%
  \ifstrequal{#1}{even_regimes}{%
    1 & $0$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(6m)[1]$; $g_1$: $(2m)[2]$; $g_2$: $(6m)[1]$; $g_3$: $(6m)[1]$ \\
    2 & $1$ & $-1,-2,-1,-1\to -1$ & $g_0$: $(1)[4,3]$; $g_2$: $(6m)[1]$; $g_3$: $(6m)[1]$ \\
    3 & $[2,\, 2m]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(3t - 1)[4]$; $g_1$: $(2m + t)[2]$; $g_2$: $(6m)[1]$; $g_3$: $(6m)[1]$ \\
    4 & $[2m + 1,\, 3m - 1]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(6m)[1]$; $g_1$: $(-6m + 3t - 1)[4]$; $g_2$: $(6m)[1]$; $g_3$: $(6m)[1]$ \\
    5 & $3m$ & $-1,-1,-1,-2\to -2$ & $g_0$: $(6m)[1]$; $g_1$: $(3m - 1)[4]$; $g_2$: $(6m)[1,3]$; $g_3$: $(m)[2]$ \\
    6 & $[3m + 1,\, 4m - 1]$ & $-2,-1,-1,-1\to -2$ & $g_1$: $(-6m + 3t - 1)[4]$; $g_2$: $(6m)[1]$; $g_3$: $(-6m + 2t)[3]$, $(-2m + t)[2]$ \\
    7 & $4m$ & $-2,-1,-2,-1\to -2$ & $g_1$: $(6m - 1)[4]$, $(6m)[2]$; $g_3$: $(2m)[3,2]$ \\
    8 & $4m + 1$ & $-2,-1,-1,-2\to -2$ & $g_1$: $(6m)[1]$; $g_2$: $(1)[2,4]$; $g_3$: $(2m + 1)[2]$ \\
    9 & $[4m + 2,\, 6m - 1]$ & $-2,-1,-1,-2\to -2$ & $g_1$: $(6m)[1]$; $g_2$: $(-4m + t)[2]$, $(-12m + 3t - 2)[4]$; $g_3$: $(-2m + t)[2]$ \\
    10 & $6m$ & $-2,-1,-1,-2\to -3$ & $g_1$: $(6m)[1]$; $g_2$: $(2m)[2]$, $(6m - 2)[4]$; $g_3$: $(4m)[2]$, $(6m)[3]$ \\
    11 & $6m + 1$ & $-3,-2,-1,-1\to -2$ & $g_2$: $(1)[3]$; $g_3$: $(1)[4]$, $(4m + 1)[2]$ \\
    12 & $[6m + 2,\, 8m - 1]$ & $-2,-2,-1,-1\to -2$ & $g_0$: $(-12m + 2t - 2)[3]$; $g_2$: $(-12m + 2t - 1)[3]$; $g_3$: $(-18m + 3t - 2)[4]$, $(-2m + t)[2]$ \\
    13 & $8m$ & $-2,-2,-1,-1\to -1$ & $g_0$: $(4m - 2)[3]$; $g_2$: $(4m - 1)[3]$; $g_3$: $(6m - 1)[4]$ \\
    14 & $8m + 1$ & $-1,-1,-1,-2\to -1$ & $g_0$: $(6m)[1]$; $g_1$: $(6m)[1]$; $g_2$: $(4m + 1)[2,3]$ \\
    15 & $8m + 2$ & $-1,-2,-1,-2\to -1$ & $g_0$: $(1)[4,2]$; $g_2$: $(4m + 2)[2]$, $(4m + 3)[3]$ \\
    16 & $[8m + 3,\, 9m]$ & $-1,-2,-1,-2\to -1$ & $g_0$: $(-24m + 3t - 4)[4]$, $(-12m + 2t - 2)[3]$; $g_2$: $(-4m + t)[2]$, $(-12m + 2t - 1)[3]$ \\
    17 & $9m + 1$ & $-1,-2,-1,-1\to -1$ & $g_0$: $(3m - 1)[4]$, $(6m)[3]$; $g_2$: $(5m + 1)[2]$; $g_3$: $(6m)[1]$ \\
    18 & $[9m + 2,\, 10m - 1]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(-24m + 3t - 4)[4]$; $g_1$: $(-18m + 2t - 2)[3]$; $g_2$: $(-4m + t)[2]$; $g_3$: $(6m)[1]$ \\
    19 & $10m$ & $-1,-1,-1,-2\to -2$ & $g_0$: $(6m - 4)[4]$; $g_1$: $(2m - 2)[3]$; $g_2$: $(6m)[1,2]$; $g_3$: $(2m - 1)[3]$ \\
    20 & $[10m + 1,\, 10m + 2]$ & $-2,-3,-3,-2\to -2$ & $g_0$: $(-8m + t - 1)[2]$, $(-24m + 3t - 6)[4]$; $g_1$: $(-18m + 2t - 3)[3]$; $g_3$: $(-18m + 2t - 1)[3]$ \\
    21 & $[10m + 3,\, 12m - 1]$ & $-2,-2,-3,-2\to -2$ & $g_0$: $(-8m + t - 1)[2]$; $g_1$: $(-30m + 3t - 6)[4]$, $(-18m + 2t - 3)[3]$; $g_3$: $(-18m + 2t - 1)[3]$ \\
    22 & $12m$ & $-2,-2,-3,-2\to -2$ & $g_0$: $(4m - 1)[2]$; $g_1$: $(6m - 6)[4]$, $(6m - 1)[2]$; $g_3$: $(6m - 1)[3]$ \\
    23 & $12m + 1$ & $-2,-2,-2,-1\to -1$ & $g_0$: $(4m)[2]$; $g_1$: $(6m - 3)[4]$; $g_3$: $(2m + 1)[2]$ \\
    24 & $12m + 2$ & $-1,-1,-2,-2\to -1$ & $g_0$: $(6m)[1]$; $g_1$: $(6m)[1,4]$; $g_2$: $(2)[3]$ \\
    25 & $12m + 3$ & $-1,-1,-1,-2\to -1$ & $g_0$: $(6m)[1]$; $g_1$: $(6m)[1]$; $g_2$: $(4)[4,3]$ \\
    26 & $[12m + 4,\, 14m + 1]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(6m)[1]$; $g_1$: $(6m)[1]$; $g_2$: $(-36m + 3t - 4)[4]$; $g_3$: $(-10m + t)[2]$ \\
    27 & $[14m + 2,\, 15m + 1]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(6m)[1]$; $g_1$: $(6m)[1]$; $g_2$: $(6m)[1]$; $g_3$: $(-42m + 3t - 5)[4]$ \\
    28 & $[15m + 2,\, 16m - 1]$ & $-1,-1,-2,-1\to -1$ & $g_0$: $(6m)[1]$; $g_1$: $(-30m + 2t - 3)[3]$, $(-14m + t - 1)[2]$; $g_3$: $(-42m + 3t - 5)[4]$ \\
    29 & $16m$ & $-1,-1,-2,-1\to -2$ & $g_0$: $(6m)[1]$; $g_1$: $(2m - 3)[3]$, $(2m - 1)[2]$; $g_3$: $(6m - 4)[4]$, $(6m)[2]$ \\
    30 & $16m + 1$ & $-2,-1,-2,-1\to -1$ & $g_1$: $(2m - 1)[3]$, $(2m)[2]$; $g_3$: $(6m - 1)[4]$ \\
    31 & $16m + 2$ & $-1,-1,-2,-1\to -1$ & $g_0$: $(1)[2]$; $g_1$: $(2m + 1)[3,2]$; $g_3$: $(6m)[1]$ \\
    32 & $16m + 3$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(1)[4]$; $g_1$: $(6m)[1]$; $g_2$: $(6m)[1]$; $g_3$: $(6m)[1]$ \\
    33 & $[16m + 4,\, 18m]$ & $-1,-2,-2,-1\to -1$ & $g_0$: $(-16m + t - 1)[2]$, $(-48m + 3t - 8)[4]$; $g_1$: $(-14m + t - 1)[2]$; $g_3$: $(6m)[1]$ \\
    34 & $18m + 1$ & $-1,-2,-2\to -1$ & $g_0$: $(2m)[2]$, $(6m - 5)[4]$; $g_1$: $(4m)[2]$ \\
  }{%
  \ifstrequal{#1}{odd_regimes}{%
    1 & $0$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(2m + 1)[2]$; $g_2$: $(6m + 3)[1]$; $g_3$: $(6m + 3)[1]$ \\
    2 & $1$ & $-1,-2,-1,-1\to -1$ & $g_0$: $(1)[4,3]$; $g_2$: $(6m + 3)[1]$; $g_3$: $(6m + 3)[1]$ \\
    3 & $[2,\, 2m + 1]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(3t - 1)[4]$; $g_1$: $(2m + t + 1)[2]$; $g_2$: $(6m + 3)[1]$; $g_3$: $(6m + 3)[1]$ \\
    4 & $[2m + 2,\, 3m + 1]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(-6m + 3t - 4)[4]$; $g_2$: $(6m + 3)[1]$; $g_3$: $(6m + 3)[1]$ \\
    5 & $3m + 2$ & $-1,-1,-1,-1\to -2$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(3m + 2)[4]$; $g_2$: $(6m + 3)[1]$; $g_3$: $(1)[3]$, $(m + 1)[2]$ \\
    6 & $[3m + 3,\, 4m + 1]$ & $-2,-1,-1,-1\to -2$ & $g_1$: $(-6m + 3t - 4)[4]$; $g_2$: $(6m + 3)[1]$; $g_3$: $(-6m + 2t - 3)[3]$, $(-2m + t - 1)[2]$ \\
    7 & $4m + 2$ & $-2,-1,-2,-1\to -2$ & $g_1$: $(6m + 2)[4]$, $(6m + 3)[2]$; $g_3$: $(2m + 1)[3,2]$ \\
    8 & $4m + 3$ & $-2,-1,-1,-2\to -2$ & $g_1$: $(6m + 3)[1]$; $g_2$: $(1)[2,4]$; $g_3$: $(2m + 2)[2]$ \\
    9 & $[4m + 4,\, 6m + 2]$ & $-2,-1,-1,-2\to -2$ & $g_1$: $(6m + 3)[1]$; $g_2$: $(-4m + t - 2)[2]$, $(-12m + 3t - 8)[4]$; $g_3$: $(-2m + t - 1)[2]$ \\
    10 & $6m + 3$ & $-2,-1,-1,-2\to -3$ & $g_1$: $(6m + 3)[1]$; $g_2$: $(2m + 1)[2]$, $(6m + 1)[4]$; $g_3$: $(4m + 2)[2]$, $(6m + 3)[3]$ \\
    11 & $6m + 4$ & $-3,-2,-1,-1\to -2$ & $g_2$: $(1)[3]$; $g_3$: $(1)[4]$, $(4m + 3)[2]$ \\
    12 & $[6m + 5,\, 8m + 3]$ & $-2,-2,-1,-1\to -2$ & $g_0$: $(-12m + 2t - 8)[3]$; $g_2$: $(-12m + 2t - 7)[3]$; $g_3$: $(-18m + 3t - 11)[4]$, $(-2m + t - 1)[2]$ \\
    13 & $8m + 4$ & $-2,-2,-1,-1\to -1$ & $g_0$: $(4m)[3]$; $g_2$: $(4m + 1)[3]$; $g_3$: $(6m + 2)[4]$ \\
    14 & $8m + 5$ & $-1,-1,-1,-2\to -1$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(6m + 3)[1]$; $g_2$: $(4m + 3)[2,3]$ \\
    15 & $8m + 6$ & $-1,-2,-1,-2\to -1$ & $g_0$: $(1)[4,2]$; $g_2$: $(4m + 4)[2]$, $(4m + 5)[3]$ \\
    16 & $[8m + 7,\, 9m + 4]$ & $-1,-2,-1,-2\to -1$ & $g_0$: $(-24m + 3t - 16)[4]$, $(-12m + 2t - 8)[3]$; $g_2$: $(-4m + t - 2)[2]$, $(-12m + 2t - 7)[3]$ \\
    17 & $9m + 5$ & $-1,-2,-1,-1\to -1$ & $g_0$: $(3m - 1)[4]$, $(6m + 2)[3]$; $g_2$: $(5m + 3)[2]$; $g_3$: $(6m + 3)[1]$ \\
    18 & $[9m + 6,\, 10m + 4]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(-24m + 3t - 16)[4]$; $g_1$: $(-18m + 2t - 11)[3]$; $g_2$: $(-4m + t - 2)[2]$; $g_3$: $(6m + 3)[1]$ \\
    19 & $10m + 5$ & $-1,-1,-1,-2\to -2$ & $g_0$: $(6m - 1)[4]$; $g_1$: $(2m - 1)[3]$; $g_2$: $(6m + 3)[1,2]$; $g_3$: $(2m)[3]$ \\
    20 & $[10m + 6,\, 10m + 7]$ & $-2,-3,-3,-2\to -2$ & $g_0$: $(-8m + t - 5)[2]$, $(-24m + 3t - 18)[4]$; $g_1$: $(-18m + 2t - 12)[3]$; $g_3$: $(-18m + 2t - 10)[3]$ \\
    21 & $[10m + 8,\, 12m + 5]$ & $-2,-2,-3,-2\to -2$ & $g_0$: $(-8m + t - 5)[2]$; $g_1$: $(-30m + 3t - 21)[4]$, $(-18m + 2t - 12)[3]$; $g_3$: $(-18m + 2t - 10)[3]$ \\
    22 & $12m + 6$ & $-2,-2,-3,-2\to -2$ & $g_0$: $(4m + 1)[2]$; $g_1$: $(6m - 3)[4]$, $(6m + 2)[2]$; $g_3$: $(6m + 2)[3]$ \\
    23 & $12m + 7$ & $-2,-2,-2,-1\to -1$ & $g_0$: $(4m + 2)[2]$; $g_1$: $(6m)[4]$; $g_3$: $(2m + 2)[2]$ \\
    24 & $12m + 8$ & $-1,-1,-2,-2\to -1$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(6m + 3)[1,4]$; $g_2$: $(2)[3]$ \\
    25 & $12m + 9$ & $-1,-1,-1,-2\to -1$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(6m + 3)[1]$; $g_2$: $(4)[4,3]$ \\
    26 & $[12m + 10,\, 14m + 8]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(6m + 3)[1]$; $g_2$: $(-36m + 3t - 22)[4]$; $g_3$: $(-10m + t - 5)[2]$ \\
    27 & $[14m + 9,\, 15m + 8]$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(6m + 3)[1]$; $g_2$: $(6m + 3)[1]$; $g_3$: $(-42m + 3t - 26)[4]$ \\
    28 & $15m + 9$ & $-1,-2,-2,-1\to -1$ & $g_0$: $(6m + 3)[1,3]$; $g_1$: $(m + 1)[2]$; $g_3$: $(3m + 1)[4]$ \\
    29 & $[15m + 10,\, 16m + 7]$ & $-1,-1,-2,-1\to -1$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(-30m + 2t - 18)[3]$, $(-14m + t - 8)[2]$; $g_3$: $(-42m + 3t - 26)[4]$ \\
    30 & $16m + 8$ & $-1,-1,-2,-1\to -2$ & $g_0$: $(6m + 3)[1]$; $g_1$: $(2m - 2)[3]$, $(2m)[2]$; $g_3$: $(6m - 1)[4]$, $(6m + 3)[2]$ \\
    31 & $16m + 9$ & $-2,-1,-2,-1\to -1$ & $g_1$: $(2m)[3]$, $(2m + 1)[2]$; $g_3$: $(6m + 2)[4]$ \\
    32 & $16m + 10$ & $-1,-1,-2,-1\to -1$ & $g_0$: $(1)[2]$; $g_1$: $(2m + 2)[3,2]$; $g_3$: $(6m + 3)[1]$ \\
    33 & $16m + 11$ & $-1,-1,-1,-1\to -1$ & $g_0$: $(1)[4]$; $g_1$: $(6m + 3)[1]$; $g_2$: $(6m + 3)[1]$; $g_3$: $(6m + 3)[1]$ \\
    34 & $[16m + 12,\, 18m + 9]$ & $-1,-2,-2,-1\to -1$ & $g_0$: $(-16m + t - 9)[2]$, $(-48m + 3t - 32)[4]$; $g_1$: $(-14m + t - 8)[2]$; $g_3$: $(6m + 3)[1]$ \\
    35 & $18m + 10$ & $-1,-2,-2\to -1$ & $g_0$: $(2m + 1)[2]$, $(6m - 2)[4]$; $g_1$: $(4m + 2)[2]$ \\
  }{%
  \ifstrequal{#1}{rows_3_to_12}{%
    3 & 32 & 47 & 2 & 3, 4, \textbf{6} \\
    4 & 300 & 155 & 3 & 4, 5, 6, \textbf{8} \\
    5 & 216 & 100 & 2 & 5, 6, \textbf{9} \\
    6 & 1{,}176 & 245 & 4 & 6, 7, 8, 9, \textbf{14} \\
    7 & 512 & 1{,}246 & 2 & 7, 8, \textbf{11} \\
    8 & 810 & 1{,}710 & 3 & 8, 9, 10, \textbf{12} \\
    9 & 2{,}000 & 1{,}608 & 2 & 9, 10, \textbf{12} \\
    10 & 726 & 2{,}082 & 3 & 10, 11, 12, \textbf{17} \\
    11 & 864 & 3{,}108 & 2 & 11, 12, \textbf{15} \\
    12 & 5{,}915 & 2{,}820 & 5 & 12, 13, 14, 15, 16, \textbf{18} \\
  }{%
  \ifstrequal{#1}{terminal_groups}{%
    Even $k=2m$ & $18m$ & 3 & $36k+3$ & $4\to 2$ & $(1)[1,2]$; $(6m)[3]$ \\
    Even $k=2m$ & $18m+1$ & 0 & $36k+4$ & $2\to 1$ & $(2m + 1)[2]$; $(6m - 2)[4]$ \\
    Even $k=2m$ & $18m+1$ & 1 & $36k+5$ & $1\to -1$ & $(4m + 1)[2]$; $(6m)[3,1]$ \\
    Even $k=2m$ & $18m+1$ & 2 & $36k+6$ & $-1\to -1$ & $(6m)[1]$ \\
    Odd $k=2m+1$ & $18m+9$ & 3 & $36k+3$ & $4\to 2$ & $(1)[1,2]$; $(6m + 3)[3]$ \\
    Odd $k=2m+1$ & $18m+10$ & 0 & $36k+4$ & $2\to 1$ & $(2m + 2)[2]$; $(6m + 1)[4]$ \\
    Odd $k=2m+1$ & $18m+10$ & 1 & $36k+5$ & $1\to -1$ & $(4m + 3)[2]$; $(6m + 3)[3,1]$ \\
    Odd $k=2m+1$ & $18m+10$ & 2 & $36k+6$ & $-1\to -1$ & $(6m + 3)[1]$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}}}%
}

%% file: main.bbl
\begin{thebibliography}{99}

\bibitem{bresar2020}
B.~Bre\v{s}ar, J.~Ferme, S.~Klav\v{z}ar, and D.~F.\ Rall,
\emph{A survey on packing colorings},
Discuss.\ Math.\ Graph Theory \textbf{40} (2020), 923--970.
\url{https://doi.org/10.7151/dmgt.2320}

\bibitem{oeisA364447}
R.~Cestnik,
\emph{Repeat $[1, 2, 1, 3]$},
OEIS entry A364447 (rev.\ 44, Sep 10 2026).
\url{https://oeis.org/A364447}

\bibitem{lean4}
L.~de~Moura and S.~Ullrich,
\emph{The Lean~4 theorem prover and programming language},
Lecture Notes in Comput.\ Sci.\ \textbf{12699} (CADE-28), Springer (2021), 625--635.
\url{https://doi.org/10.1007/978-3-030-79876-5_37}

\bibitem{goddardxu2012}
W.~Goddard and H.~Xu,
\emph{The $S$-packing chromatic number of a graph},
Discuss.\ Math.\ Graph Theory \textbf{32} (2012), 795--806.
\url{https://doi.org/10.7151/dmgt.1642}

\bibitem{gozupek2024}
D.~G\"oz\"upek and I.~Peterin,
\emph{Grundy packing coloring of graphs},
\href{https://arxiv.org/abs/2409.00697v2}{arXiv:2409.00697v2} (2024).
\url{https://arxiv.org/abs/2409.00697}

\bibitem{levzzzlean}
levzzz5154,
\emph{open-problems-lean}, module \texttt{SelfBanning} (commit \texttt{5fac952e5e}).
\url{https://github.com/levzzz5154/open-problems-lean}

\bibitem{trureturing}
The Omega Institute,
\emph{trureturing}, pull request 11864: \emph{Prove eventual periodicity of every OEIS A398589 row} (2026).
\url{https://github.com/the-omega-institute/trureturing/pull/11864}

\bibitem{oeisA007978}
J.~Shallit,
\emph{Least non-divisor of $n$},
OEIS entry A007978 (rev.\ 67, Oct 19 2026).
\url{https://oeis.org/A007978}

\bibitem{oeisA398589}
J.~B.\ Weinstein,
\emph{Self-banning irregular triangle},
OEIS entry A398589 (rev.\ 33, Sep 27 2026).
\url{https://oeis.org/A398589}

\bibitem{oeisA399708}
J.~B.\ Weinstein,
\emph{Row 2 of the self-banning triangle},
OEIS entry A399708 (rev.\ 15, Sep 15 2026).
\url{https://oeis.org/A399708}

\bibitem{oeisA399709}
J.~B.\ Weinstein,
\emph{Row 3 of the self-banning triangle},
OEIS entry A399709 (rev.\ 10, Sep 15 2026).
\url{https://oeis.org/A399709}

\end{thebibliography}
